\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A ternary cubic stable under all power substitutions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}

\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries A ternary cubic stable under all power substitutions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a ternary cubic whose solvability is undecidable
on a punctured affine line and whose solutions do not change
when all roots of the coordinate are adjoined.
The assertion holds over every domain of characteristic zero
and extends to finite sums with nonnegative real exponents.
We separate the possible unit factors by the orders of their
frequencies on each finite cover.
Two Taylor conditions at cube roots of unity then force both
units in the cubic to descend to the same integral ring.
Over torsion-free monoid algebras with the prescribed
binomial inverted, this family encodes the halting set
exactly when the chosen monomial is a nonunit.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote the manuscript and ran the example checks.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage

\section{Introduction}

A unit on a punctured line can have a different order at
each puncture. Under \(S=T^k\) one removed point away from
zero gives \(k\) removed points. Even if a cubic has only
solutions with integer coefficients on the original line,
there could be new solutions on every higher cover. We
construct one equation for which all these covers preserve
the full solution set.

\subsection{Background}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} gave Diophantine representations
of computably enumerable sets over the integers.
Denef~\cite{DenefPoly} interpreted integer arithmetic
using a polynomial Pell equation. Moret-Bailly and
Shlapentokh~\cite[Theorem~1]{MS27} proved undecidability
for every proper holomorphy ring of a recursive
one-variable function field of characteristic zero.
Their theorem includes punctured affine lines over
recursive fields and places no fixed bound on the
number of unknowns.

In a companion construction~\cite{ZhuSmooth41}, one
can restrict the punctures to orders \(1,2,p,2p\)
for finitely many odd primes \(p\). A cubic in three
unknowns then gives undecidability with descent of every
coordinate. Replacing that list of punctures by all
the \(2N\)-th roots of unity introduces composite
orders. The earlier single-binomial argument assumes
that \(\Phi_{2N}\) is irreducible over the fraction
field of the constants. We obtain a different cubic
for which the constants can be arbitrary.

Our first step is Theorem~\ref{th:open41}, where we give
the complete argument for the original coordinate.
Its character calculation alone does not suffice after
power substitution. Theorem~\ref{th:port42} uses a new
choice of primes and a second projection, this time to
the frequencies of exact order on each orbit. The
finite-complexity prime theorem of Tao and
Ter\"av\"ainen~\cite[Theorem 1.6]{TT36} permits a
prescribed congruence and a positive relative spacing
between the prime positions.

\subsection{The common equation}

Fix a computably enumerable set \(K_0\) of nonnegative
integers complete under computable many-one reductions.
Use \(\mathbb N=\{0,1,\ldots\}\).

\begin{definition}
For a totally ordered abelian group \(\Gamma\), write
\([a]\) for its monomial of exponent \(a\), so
\([a][b]=[a+b]\) and \([0]=1\).
For \(s>0\) in \(\Gamma\) and an integer \(M>0\) put
\[
 \mathcal R_D(\Gamma,s,M):=
     D[\Gamma_{\ge0}]\big[1/(1-[s]^M)\big].
\]
Here \(D\) is any domain of characteristic zero.
The smallest exponent of a nonzero finite sum is additive
under multiplication, so this localisation is a domain.
The substitution \(S=[s]\) embeds
\(\mathbb Z[S,1/(1-S^M)]\) in it.

\end{definition}

\begin{restated}{th:port42}
There exist an effectively computable squarefree even \(M\) and
\(A,H,F_0,F_1\in\mathbb Z[S]\), independent of
\(\Gamma,s,D\), such that for every \(e\in\mathbb N\)
the cubic
\[
      XY\big(F_0(S)+e F_1(S)-A(S)X+H(S)Z\big)=1
\]
over \(\mathcal R_D(\Gamma,s,M)\) has a solution if and only
if \(e\in K_0\). Every solution has all three coordinates
in \(\mathbb Z[S,1/(1-S^M)]\).
The hypersurface is smooth over this smallest ring.
Its generic fibre is a split torus, with Zariski dense
solutions there at every affirmative input.
\end{restated}

The result extends to monoids without an order. Let \(C\) be any
additive submonoid of a torsion-free abelian group, containing
zero. Thus it may contain nonzero elements together with their
negatives. For \(0\ne s\in C\) put \(S=[s]\) and
\[
            R=D[C][1/(1-S^M)] .
\]
\begin{restated}{th:monoid42}
Use the same \(M,A,H,F_0,F_1\) as in
Theorem~\ref{th:port42}, for every characteristic-zero
domain \(D\) and every \(C,s\) as above.
If \(-s\notin C\), then for each \(e\) the solutions of
\eqref{eq:port42} in \(R\) are exactly those in
\(\Z[S,1/(1-S^M)]\). In particular the set of soluble inputs
is \(K_0\). If \(-s\in C\), every input is soluble, with
\(X=Y=1\). These alternatives are equivalent to \(S\)
being a nonunit or a unit of \(R\), respectively.
\end{restated}

For example, take \(S=uv^2\) in the monoid algebra
\(D[u,u^{-1},v^2,v^3]\). An integral weight sends
\(u^i v^j\) to \(U^{2i-j}T^j\), so \(S\) goes to
\(T^2\) without a coefficient. Adjoining \(v^{-1}\)
instead makes every input soluble.

Only the parameter \(e\) varies in the decision problem.
For a constant ring with no given computable presentation
the inputs are the displayed symbolic equations with integer
coefficients. No algorithm on the constants is needed.
The result concerns finite sums. We do not pass to
formal series or to the field of fractions.

Figure~\ref{fig:roots42} shows why exact orders help.
On the sixth cover the monomial \(T^4\) has order three
under rotation. Its third power is already a power of
\(S\), so filtering the multiples of four alone would mix
the two orders. We separate order six first and descend
through the divisors.
\begin{figure}[ht]
\centering
\begin{tabular}{c|rrrrrr}
\toprule
Exponent modulo six & 0&1&2&3&4&5\\
\midrule
Order under rotation &1&6&3&2&3&6\\
First multiple of six in this power sequence
 & \(0\)&\(6\)&\(6\)&\(6\)&\(12\)&\(30\)\\
\bottomrule
\end{tabular}
\caption{For \(S=T^6\) and \(0\le d<6\) the order is
\(h=6/\gcd(6,d)\). The last row gives the exponent
\(dh\) of the first invariant positive power of \(T^d\).}
\label{fig:roots42}
\end{figure}

\section{An arithmetic circuit at prime positions}
\label{sec:pos41}

We need a finite list of pairs of positions whose sums
record the gates of a circuit. Repeated sums will record
addition. The use of distinct positions for the two
factors leaves the coefficients at doubled positions free.

\begin{lemma}\label{lem:circuit40}
There is a finite set \(P\) of distinct rational linear forms
in independent parameters with no proper midpoint in \(P\).
Among sums \(s\) of two distinct elements of \(P\) one can
specify a set \(I\) and prescribe integer constants \(c_s(e)\),
one equal to \(e\) and the others fixed, so that
\begin{equation}\label{eq:wire40}
 e\in K_0\quad\Longleftrightarrow\quad
 \exists (z_i)_{i\in P}\in\mathbb Z^P\quad
 \sum_{\substack{\{i,j\}\subset P,\ i\ne j\\i+j=s}}
         z_i z_j=c_s(e)\quad(s\in I).
\end{equation}
The sums run over unordered pairs, with equality of positions
and sums interpreted as equality of linear forms.
\end{lemma}

\begin{proof}
Use the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Mat} to represent \(K_0\) by an integer
polynomial equation. Replace each nonnegative witness by
a sum of four squares, so the new witnesses range over
the integers. A circuit computing that polynomial
has one variable for each wire. Write each gate and each
constant assignment as a sum of signed products equal to
a fixed integer, allowing factors equal to one.
Use \(x_{\rm in}\cdot1=e\) for the input assignment.

Take an independent position for each wire. Use a new
parameter \(s\) for each equation of the circuit.
For every product in it use a fresh parameter \(u\)
and put its two signed factors at positions \(u,s-u\).
Prescribe the right hand side at \(s\).
Two further independent positions \(*,b\) have prescribed
product one at \(*+b\). To set a constant sign
\(\epsilon\in\{1,-1\}\) at a position \(j\), prescribe
\(\epsilon\) at \(*+j\). To copy wire \(i\) to position
\(j\) with sign \(\epsilon\), use a new parameter \(v\)
and positions \(v-i,v-j\) with constant signs
\(-\epsilon,1\). Prescribe zero at \(v\).

A prescribed sum involving \(*\) requires that position.
Only the two positions built from \(v\) have nonzero
coefficient of that parameter, so the sum at \(v\)
uses exactly the intended two pairs. At a gate sum
the independent \(u\)'s force the indicated pairs.
For a proper midpoint, the coefficients of each \(v\)
would have to agree in all three positions, since they
are either zero or one. Only two positions use a given
\(v\), so none can occur. The same test with the gate
parameters leaves either independent positions or three
positions \(s-u\) at the same gate. Neither admits a
proper midpoint. Finally \(z_*z_b=1\) forces
\(z_*=z_b=\pm1\). Dividing all entries by \(z_*\)
preserves every sum and recovers the circuit. Conversely
any circuit solution extends with \(z_*=z_b=1\).
\end{proof}

Fix \(n_0\ge3\) and let \(k\) initially be a new independent
parameter. Write
\[
 k_0:=0,\qquad k_1:=k,\qquad k_i:=4(i-1)k
                       \quad(2\le i\le n_0-2).
\]
For every distinct sum \(s\) of two different members
of \(P\), introduce one further position
\[
 q_s:=
 \begin{cases}
    s/2+k & s\in I,\\
    (s+k)/2 & s\notin I .
 \end{cases}
 \qquad
 B:=P\cup(P+k)\cup\{q_s\}.
\]
These positions are distinct by the midpoint condition.
The coefficient of \(k\) in a position is \(0,1/2\) or \(1\).

\begin{lemma}\label{lem:primepos40}
For any prescribed positive \(M\), one can effectively
specialise the positions in \(B\) to distinct primes
coprime to \(2M\) in \((4r/5,9r/10)\), where \(r\)
is an arbitrarily large integer and \(k\) is an even
integer at least four with \(k_{n_0-2}<r/50\).
All the displayed relations defining the positions hold.
The sum equalities in~\eqref{eq:wire40} are preserved,
including the absence of unintended pairs. Moreover,
\begin{enumerate}
\item the only repeated values among \(p+k_i\)
for \(p\in B\), \(0\le i\le n_0-2\), are
\(p+k_1=(p+k)+k_0\) for \(p\in P\),
\item no \(2p+k_i\) with \(p\in B\) equals
\(s+k\) for \(s\in I\), and
\item the values \(s+k,s+2k\) for distinct pair sums
\(s\) of elements of \(P\) are all distinct.
\end{enumerate}
\end{lemma}

\begin{proof}
First check the assertions formally. In (i) the only
shift difference small enough for an equality is \(k\).
A position of coefficient one in \(k\) can match a
shifted position in \(P\) only if it belongs to \(P+k\),
since no midpoint belongs to \(P\). In (ii), after setting
\(k=0\), a position in \(P\cup(P+k)\) would give a
proper midpoint. A position \(q_{s'}\) would require
\(s'=s\), and then \(2q_s=s+2k\), already too far.
Assertion (iii) follows from independence of \(k\).

Choose rational parameter values with \(k>0\) avoiding
the finitely many proper hyperplanes of unintended
equalities. Clear denominators and scale by four.
Translate all positions into an interval \([0,L]\)
of integers, keeping the shift unchanged. Under an
affine map \(p\mapsto a+bp\) the shift becomes \(bk\)
and a pair sum becomes \(2a+bs\). Apply \(a+bp\) to
each independent position \(p\), and \(2a+bs,2a+bv\) to
the gate and copy parameters \(s,v\) respectively.
All the required
relations and inequalities of distinctness persist.
By Green and Tao~\cite{GreenTao39} one can place
\([0,L]\) on the last \(L+1\) terms of a sufficiently
long increasing arithmetic progression of primes.
As its length increases the minimum of this final segment
tends to infinity, the ratio of its largest to its
smallest term tends to one, and its common difference
divided by its minimum tends to zero. This gives the
stated bounds for some integer \(r\), avoiding all
prime divisors of \(2M\). Exhaustive search suffices.
\end{proof}

\section[One binomial over arbitrary constants]{A single binomial over arbitrary constant domains}
\label{sec:open41}

The binomial \(1-T^{2N}\) has \(2N\) distinct roots
in characteristic zero. If all are available as constants,
a unit on the punctured line can assign them independent
multiplicities. We remove the irreducibility hypothesis
of the companion construction~\cite{ZhuSmooth41} for the cubic by adding
two successive Taylor conditions at the primitive cube
roots of unity. Both conditions use the same quotient
variable as the original equation.

\subsection{Units and their logarithmic derivatives}

Throughout this section let \(N\) be odd, squarefree and
prime to three. Write \(\lambda:=\exp(2\pi i/3)\),
\(\Psi:=1+T+T^2\), and \(\mathcal D:=T\,d/dT\).
For a characteristic-zero domain \(D\) put
\[
               A_D:=D[T,1/(1-T^{2N})].
\]
A unit \(U\) with \(U(0)=1\) is a product of factors
\(1-\xi T\) for \(\xi^{2N}=1\), with integer exponents
of either sign. Indeed this holds after factoring the
numerators of \(U\) and its inverse over an algebraic
closure of the fraction field. These normalised units
can therefore be studied in a cyclotomic field embedded
in \(\mathbb C\), regardless of the original constants.
All their Taylor coefficients at zero are algebraic
integers. For \(j\ge1\) we write
\(\mathcal D^j\log U:=\mathcal D^{j-1}(\mathcal DU/U)\).
This notation requires no choice of logarithm.

For a divisor \(f\mid N\) take a primitive character
\(\chi\) of conductor \(f\), including the trivial character
when \(f=1\). Write \(\zeta_f:=\exp(2\pi i/f)\). Use
brackets for formal exponent vectors in the complex
vector space with basis \([1-\xi T]\), \(\xi^{2N}=1\).
In particular brackets on a product mean addition.
For \(d\mid 2N/f\) consider the vectors
\[
 E_{\chi,d}:=\sum_{a\in(\mathbb Z/f)^\times}
        \chi(a)[1-\zeta_f^aT^d].
\]
For \(f=1\) the vector is \([1-T^d]\).
The brackets are defined since \(df\mid 2N\).

\begin{lemma}\label{lem:characters41}
These vectors form a basis. For each \(j\ge2\), the
functional \((\mathcal D^j\log U)(\lambda)\), extended
linearly to exponent vectors, has value on \(E_{\chi,d}\)
equal to
\begin{equation}\label{eq:node41}
 C_{\chi,j}\,\epsilon_{\chi,d}\,x_d^j,\qquad
 (x_d,\epsilon_{\chi,d}):=
 \begin{cases}
 (d,1)& d\equiv1\pmod3,\\
 (-d,\chi(-1))& d\equiv-1\pmod3 ,
 \end{cases}
\end{equation}
where \(C_{\chi,j}\ne0\) is independent of \(d\).
\end{lemma}

\begin{proof}
Let the group of invertible residues modulo \(N\)
permute the roots by the corresponding odd powers,
acting linearly on the exponent space. The character
on \(E_{\chi,d}\) is \(\chi^{-1}\). For fixed \(\chi\),
the first term of the formal logarithm of \(E_{\chi,d}\)
at zero is
\[
               -T^d \sum_a\chi(a)\zeta_f^a .
\]
The Gauss sum is nonzero. For \(f>1\) it is a product,
up to roots of unity, of nontrivial prime Gauss sums by
the Chinese remainder theorem. At a prime \(p\) the
squared absolute value is \(p\), by grouping the double
sum according to the ratio of the two nonzero residues.
For \(f=1\) the sum is one. The different initial degrees
give independence for fixed \(\chi\), and distinct
characters give independent spaces. At every prime
\(p\mid N\) there are \(p-2\) choices of nontrivial
local character, or two choices of whether \(p\mid d\)
for a trivial local character. Including the two choices
at \(2\), this counts \(2\prod_{p\mid N}p=2N\) vectors.

Substitution of \(T^d\) gives the factor \(d^j\) in
the logarithmic derivative. If \(\lambda^d=\lambda^{-1}\),
invert \(T\) and change \(a\) to \(-a\).
Inversion of a factor introduces a constant and a
monomial, both killed in logarithmic order \(j\ge2\).
This gives~\eqref{eq:node41} with
\(C_{\chi,j}\) the value at \(d=1\).

To verify nonvanishing, set \(T=\exp(2\pi i z)\).
Up to a common nonzero factor the value at \(d=1\) is
\[
        \sum_a\chi(a)\sum_{m\in\mathbb Z}
                  (1/3+a/f-m)^{-j}.
\]
Indeed the second derivative of
\(\log(1-\exp(2\pi i z))\) is
\(-\pi^2/\sin^2(\pi z)\). The partial fraction expansion
\(\pi^2/\sin^2(\pi z)=\sum_m(z-m)^{-2}\)
follows by subtracting the two sides. The difference is
entire and periodic and tends uniformly to zero at both
ends of a vertical strip of width one, by comparison
with the integral of \((t^2+|\operatorname{Im}z|^2)^{-1}\).
Liouville's theorem and differentiation give the formula.
After factoring out \((3f)^j\), the denominators before
taking powers are \(f+3a-3fm\). Exactly one has absolute
value one, since the corresponding \(a\) is prime to
\(f\). Each larger absolute value occurs at most once,
as all signed denominators have the same nonzero residue
modulo three. The remaining terms have total absolute
value at most \(\sum_{h\ge2}h^{-2}<1\).
\end{proof}

We use this basis to test rationality. Suppose some
coefficients of the logarithm at zero are rational and
\[
          (\mathcal D^j\log U)(\lambda)\in\mathbb Q(\lambda)
                            \qquad (2\le j<L).
\]
Both properties persist on applying the group just used,
since the action on the \(2N\)-th roots extends while
fixing \(\lambda\). The exponent vector of \(U\) has
integer entries. Consequently each specified functional
is constant on its orbit. Projecting the orbit by a
nontrivial character makes all those values zero.
This projection uses the linear permutation action, so
no automorphism of the character values is needed.

For a fixed nontrivial character, the logarithmic
coefficient at degree \(d\) can see only basis indices
dividing \(d\). If the smaller divisors have already
been removed, a rational coefficient at \(d\) removes
that index by the nonzero Gauss sum in the proof.
If at most \(L-2\) indices remain, the derivatives at
\(\lambda\) remove them all. Indeed~\eqref{eq:node41}
gives consecutive powers starting at two of distinct
nonzero signed integers. The matrix has full column rank
by the Vandermonde determinant. Once every nontrivial
component vanishes the multiplicities are constant on
Galois orbits. Thus \(U\) is a unit of \(A_{\mathbb Z}\),
by grouping the normalised cyclotomic factors.

\subsection{Lifting prescribed exponents over the integers}

Take the prime positions of Lemma~\ref{lem:primepos40}
for \(n_0=3\), avoiding the primes two and three.
Add unused independent positions to the initial circuit
before that lemma if necessary so that \(|P|\ge8\).
We retain \(B,P,I,q_s,c_s(e),k,r\) from the construction.
In particular \(B\) consists of primes in
\((4r/5,9r/10)\), \(4\le k<r/50\), and \(r\) is
large enough that \((4r/5)^2>2r\).

Take three further distinct primes greater than \(2r\)
and congruent to one modulo three. Such primes can be
found by search. A prime divisor of \(a^2+a+1\) for
\(a\) divisible by three and all primes to be avoided
has this property, by the order of \(a\).
Let \(N\) be the product of these three primes and all
the primes in \(B\). Put
\[
 b:=|B|,\quad u:=b-|P|\ge8,\quad h:=2^{b+3},
 \quad
 L_0:=h-u+1,\quad L_1:=h-2b+2,\quad L:=L_0+L_1.
\]
There are \(2h\) divisors of \(2N\).
Call the \(2+2b\) divisors \(1,2,p,2p\), \(p\in B\),
the small divisors. All remaining divisors exceed \(2r\).
For \(d\mid 2N\) use \(x_d\) as in~\eqref{eq:node41}.
We refer to the two residue classes modulo three as
the two classes of divisors.

\begin{lemma}\label{lem:adjust41}
Any product of integral powers of \(1-T^d\) at small
divisors can be multiplied by such powers at the
remaining divisors to give a unit \(V\) satisfying
\[
                    V(\lambda)=1,\qquad V(T^{-1})=V(T).
\]
There are infinitely many such completions.
\end{lemma}

\begin{proof}
For exponents \(v_d\), it suffices that their sum within
each class be zero and that \(\sum_d d v_d=0\).
First cancel each small exponent at the multiple of
its index by one of the three extra primes. The remaining
weighted sum is an integer combination of differences
\(d-e\) between divisors in the same class, where \(d,e\)
are prime to the two other extra primes \(p',p''\).
Each difference is an integer combination of
\(p'd-p'e\) and \(p''d-p''e\) by B\'ezout.
These involve only remaining divisors and preserve the
class sums. They therefore allow the required correction.
The three homogeneous conditions on the remaining
divisors have a nonzero integral kernel, and different
exponent vectors give different units by their first
differing Taylor coefficient.
\end{proof}

Put \(Q(T):=(T+1+T^{-1})^{L_0}\), viewed locally at
the roots of \(\Psi\). Congruences there can use Laurent
polynomials because \(T\) is invertible modulo \(\Psi^L\).

\begin{lemma}\label{lem:interpolate41}
There is an effective integer \(G>0\) with the following
property. Suppose the prescribed \(a_d\) of \(U\) at small
divisors are multiples of \(G\), and \(V\) is any completion in
Lemma~\ref{lem:adjust41}. Then infinitely many completions
\(U=\prod_{d\mid2N}(1-T^d)^{a_d}\) with integer exponents
satisfy
\begin{equation}\label{eq:lift41}
              U\equiv1+GQ(T)(1-V)\pmod{\Psi^L}.
\end{equation}
\end{lemma}

\begin{proof}
We impose four linear conditions on the full exponent
vector. In each class require \(\sum a_d=\sum d a_d=0\).
Then \(U(\lambda)=1\) and \(\mathcal D\log U\) vanishes
there. The right hand side of~\eqref{eq:lift41} also
has value one and zero first derivative. Its formal
logarithm at \(\lambda\) agrees with \(GQ(1-V)\)
through order \(L-1\), since \(2L_0\ge L\).
For \(2\le j<L\) prescribe
\begin{equation}\label{eq:rows41}
 \sum_{d\mid2N}a_d x_d^j
      =G\,\frac{\mathcal D^j(Q(1-V))(\lambda)}
                      {C_{\mathbf 1,j}},
\end{equation}
using~\eqref{eq:node41} for the trivial character
\(\mathbf 1\). Equal logarithmic derivatives through
these orders give the congruence at \(\lambda\).
Conjugation gives it at \(\lambda^{-1}\) as well.

The ratios on the right are rational with a common
effective denominator independent of \(V\).
Indeed \(Q(1-V)\) is invariant under inversion. Thus
conjugation multiplies its \(j\)-th derivative under
\(\mathcal D\) at \(\lambda\) by \((-1)^j\).
The denominator has the same transformation by the
inversion formula for \(j\ge2\), and all values lie
in \(\mathbb Q(\lambda)\). For bounded denominators
expand each factor of \(V\) at \(\lambda\) after dividing
it by its value there. Every coefficient of order \(m\)
lies in \(3^{-m}\mathbb Z[\lambda]\), since the only
denominators come from \(1-\lambda^{\pm1}\) and the
generalised binomial coefficients are integers.
The product of the removed values is one.
This gives a bound through order \(L-1\), including
after the indicated differentiations, and the finitely
many nonzero \(C_{\mathbf 1,j}\) are computable.

On the \(2h-2-2b\) remaining divisors the four initial
rows and the \(L-2\) power rows have full row rank.
A dependence would give a polynomial of degree at most
\(L-1\), with no constant or linear term, agreeing with
one affine function on the positive nodes \(x_d\) and
another on the negative nodes. Each class has at least
two remaining divisors. By Rolle's theorem its second
derivative would have at least \(2h-2-2b-4\) distinct
zeros, exceeding \(L-3\) since \(u\ge8\).
Thus the polynomial and then both affine functions vanish.
There are strictly more columns than rows, since
\[
                 2h-2-2b-(L+2)=u-7>0.
\]

Choose \(G\) to be a common denominator of the ratios
times the absolute determinant of a nonsingular square
minor of full row size. Subtract the contributions of the
prescribed small exponents. Every remaining right hand
side is now an integer multiple of that determinant,
so the adjugate gives an integral completion. The
nonzero integral kernel gives infinitely many.
All congruences with integral units hold in \(A_{\mathbb Z}\)
by clearing denominators and dividing by the monic
polynomial \(\Psi^L\).
\end{proof}

\subsection{A cubic with one denominator}

Set \(C:=2G\) and \(H:=T^{2r}\Psi^L\).
Choose integral polynomials \(A,F_e\), with \(A\)
fixed and \(F_e\) affine in \(e\), by the congruences
\begin{equation}\label{eq:crt41}
\begin{array}{c|cc}
 & \bmod\, T^{2r} & \bmod\,\Psi^L\\ \hline
 A & C T^k & G Q\\
 F_e & 1+C T^k+C\displaystyle\sum_{s\in I}c_s(e)T^{s+k}
                          & 1+G Q .
\end{array}
\end{equation}
The two moduli are comaximal over \(\mathbb Z[T]\)
because \(\Psi(0)=1\). The representatives of \(Q\)
modulo \(\Psi^L\) can be found over the integers.
Consider the equation
\begin{equation}\label{eq:open41}
                   XY(F_e-A X+H Z)=1 .
\end{equation}

\begin{theorem}\label{th:open41}
For every domain \(D\) of characteristic zero and every
\(e\in\mathbb N\), equation~\eqref{eq:open41} has a solution
over \(D[T,1/(1-T^{2N})]\) if and only if \(e\in K_0\).
Every solution belongs to
\(\mathbb Z[T,1/(1-T^{2N})]^3\). The equation is smooth
over this integral ring. Its generic fibre is a split
two-dimensional torus, and the solutions are Zariski
dense there at every affirmative input. The data
\(N,A,F_e,H\) are effective and independent of \(D\).
\end{theorem}

\begin{proof}
Write \(U:=F_e-A X+H Z\), \(V:=X\).
The equation requires two units with
\begin{equation}\label{eq:twocong41}
            U+A V\equiv F_e\pmod H .
\end{equation}
Conversely these units determine \(Y=(UV)^{-1}\) and
\(Z=(U+A V-F_e)/H\).

\emph{The coefficients at zero.}
We first work over \(A_D\). Any normalised unit
\(W\equiv1\bmod T^3\) has an expansion
\begin{equation}\label{eq:short41}
 W\equiv1+\sum_{p\in B} z_p T^p
       +\sum_{p\in B} w_p T^{2p}
       +\sum_{\substack{p,q\in B\\p<q}} z_p z_q T^{p+q}
                                            \pmod{T^{2r}}
\end{equation}
with algebraic integer coefficients \(z_p,w_p\) understood
as the contributions from a single prime. To see the support,
write \(W=\prod_{\xi^{2N}=1}(1-\xi T)^{m_\xi}\).
The logarithmic coefficient of degree \(j\) is
\(-\sum m_\xi\xi^j/j\). Its vanishing at \(1,2\)
propagates by Galois conjugation to every \(j\)
with \(\gcd(j,2N)=1,2\), respectively. Below \(2r\)
only \(p,2p\) for \(p\in B\) remain. Exponentiating
gives~\eqref{eq:short41}, since three primes already
sum to more than \(2r\). Each \(z_p\) is the actual
Taylor coefficient there, and \(w_p\) is the coefficient
at \(2p\) after subtracting contributions of distinct
pairs. Hence both are algebraic integers.

The congruence at zero first gives \(U\equiv1\bmod T^3\),
as \(k\ge4\). Now~\eqref{eq:short41} gives
\(U\equiv1\bmod T^{\min B}\).
Reading degrees \(k,k+1,k+2\) gives \(V\equiv1\bmod T^3\),
since the nonzero integer \(C\) cancels in \(D\).
Write \(z_{U,p},z_{V,p}\) for the two lists in
\eqref{eq:short41}. By Lemma~\ref{lem:primepos40}(i)
the only possibly nonzero entries are
\begin{equation}\label{eq:copy41}
       z_{V,p}=z_p,\qquad z_{U,p+k}=-Cz_p
                                  \qquad (p\in P).
\end{equation}

\emph{Descent of the first unit.}
At the other modulus we have
\[
             U\equiv1+GQ(1-V)\pmod{\Psi^L}.
\]
In particular \(U\equiv1\bmod\Psi^{L_0}\).
Apply the character argument following
Lemma~\ref{lem:characters41}. For a nontrivial character
of prime conductor \(f\) there are \(h\) indices
\(d\mid 2N/f\). The coefficients of \(\log U\)
at \(1,2\) vanish, as do those at the \(u\) primes
of \(B\setminus(P+k)\). At most one of those primes
is unavailable because it equals \(f\). Thus at most
\(h-2-(u-1)=L_0-2\) indices remain. For conductors
with at least two prime factors there are at most
\(h/2\) indices to begin with, fewer than \(L_0-2\).
The derivatives of orders \(2,\ldots,L_0-1\)
at \(\lambda\) kill every such component. We conclude
that \(U\) is a unit of \(A_{\mathbb Z}\).

\emph{Descent of the second unit.}
At zero, division by \(C T^k\) in the congruence
now shows that the coefficients of \(V\) through
degree \(2r-k-1\) are rational. This includes every
small divisor. In particular the entries \(z_p\)
of~\eqref{eq:copy41} are rational algebraic integers,
hence integers. The logarithmic coefficients at all
small divisors are rational as well.

At \(\lambda\) the factor \(Q\) vanishes to order
\(L_0\). Dividing the other congruence by \(GQ\)
gives
\[
          V\equiv1-\frac{U-1}{GQ}
                         \pmod{(T-\lambda)^{L_1}} .
\]
The right hand side is regular there and its Taylor
coefficients lie in \(\mathbb Q(\lambda)\).
As \(V(\lambda)\ne0\), the same field contains its
logarithmic derivatives through order \(L_1-1\).
For a prime conductor at least \(2+2b-2=2b\)
of the \(h\) indices are small divisors. Remove these
in increasing order, leaving at most \(h-2b=L_1-2\).
For any other nontrivial conductor \(h/2<L_1-2\).
The derivative test gives \(V\in A_{\mathbb Z}^\times\).
The formulas for \(Y,Z\) give their descent too.
For \(Z\), clear the inverted binomial from the numerator.
It is coprime to \(H\) over \(\mathbb Q\) since \(3\nmid N\),
so the resulting integer polynomial is divisible by
\(H\) over the fraction field. Monic division gives
the quotient over the integers.

\emph{Recovery of the circuit.}
For each sum \(s\) of distinct positions in \(P\) write
\[
           d_s:=\sum_{\substack{\{p,q\}\subset P,\ p\ne q\\p+q=s}}
                                     z_pz_q .
\]
In \(U+C T^k V\) the distinct pairs give \(C d_s\)
at \(s+k\) and \(C^2d_s\) at \(s+2k\).
By Lemma~\ref{lem:primepos40}(ii)--(iii) the first
position for \(s\in I\) has no other contribution.
Thus \(d_s=c_s(e)\) on the specified sums,
which gives \(e\in K_0\) by Lemma~\ref{lem:circuit40}.

\emph{Simultaneous construction of the two units.}
Conversely take integers solving~\eqref{eq:wire40}.
Assign the linear coefficients by~\eqref{eq:copy41},
using zero elsewhere. To cancel the unwanted products set
\[
 w_{U,q_s}:=
 \begin{cases}
       -C^2d_s & s\in I,\\
       -C d_s & s\notin I ,
 \end{cases}
 \qquad
 w_{V,q_s}:=
 \begin{cases}
       0 & s\in I,\\
       -C d_s & s\notin I .
 \end{cases}
\]
Set all other \(w\)'s to zero. For \(s\in I\)
we have \(2q_s=s+2k\). Otherwise \(2q_s=s+k\)
and the shifted term from \(V\) contributes
\(-C^2d_s\) at \(s+2k\). This gives the required
congruence at zero.

For each prime realise the assigned \(z,w\) in either
unit by the two factors
\[
          (1-T^p)^{-z}(1-T^{2p})^{(z^2+z)/2-w}.
\]
The exponents at \(1,2\) are zero. In \(U\) every
small exponent is divisible by \(G\) since \(C=2G\).
First complete \(V\) by Lemma~\ref{lem:adjust41}.
Then complete \(U\) by Lemma~\ref{lem:interpolate41}.
No added divisor changes the congruence at zero.
Both congruences now hold over \(A_{\mathbb Z}\),
which proves existence.

\emph{Geometry.}
The partial derivative in \(Y\) is \(Y^{-1}\) on
the hypersurface. Over \(\mathbb Q(T)\) replace \(Z\)
by \(U\) and eliminate \(Y\), giving the torus with
coordinates \(U,V\). The construction admits infinitely
many values of \(V\) and infinitely many values of \(U\)
for each of them. A Laurent polynomial vanishing on
all these pairs must vanish identically, first as a
polynomial in \(U\) and then in \(V\).
\end{proof}

In particular, for any number field \(K\) with ring of
integers \(\mathcal O_K\), the ring
\(\mathcal O_K[T,1/(1-T^{2N})]\) has the same solutions
as the ring with constants \(\mathbb Z\).
This includes \(K=\mathbb Q(\zeta_{2N})\), in which every
puncture is rational. The same holds over
\(\overline{\mathbb Q}\) and \(\mathbb C\).
These statements concern functions on the open line,
with \(T\) still an indeterminate. They give no reduction
to a cubic in three ordinary integers.

\section[Arbitrary roots of the coordinate]{A cubic unchanged by adjoining every root of the coordinate}
\label{sec:port42}

Adjoining \(T^{1/k}\) to the ring in
Theorem~\ref{th:open41} replaces \(2N\) geometric punctures
by \(2Nk\). We construct a cubic for which this operation
adds no solutions, simultaneously for every \(k\ge1\).
Thus its undecidability persists for finite sums of
arbitrary nonnegative rational powers. The proof will
also allow real exponents. We work throughout with finite
sums and the indicated localisation.

\paragraph{The rings and the assertion.}

For a totally ordered abelian group \(\Gamma\), write
\([a]\) for its monomial of exponent \(a\), so
\([a][b]=[a+b]\) and \([0]=1\).
For \(s>0\) in \(\Gamma\) and an integer \(M>0\) put
\[
 \mathcal R_D(\Gamma,s,M):=
     D[\Gamma_{\ge0}]\big[1/(1-[s]^M)\big].
\]
Here \(D\) is any domain of characteristic zero.
The smallest exponent of a nonzero finite sum is additive
under multiplication, so this localisation is a domain.
The substitution \(S=[s]\) embeds
\(\mathbb Z[S,1/(1-S^M)]\) in it.

\begin{theorem}\label{th:port42}
There exist an effectively computable squarefree even \(M\) and
\(A,H,F_0,F_1\in\mathbb Z[S]\), independent of
\(\Gamma,s,D\), such that for every \(e\in\mathbb N\)
the cubic
\begin{equation}\label{eq:port42}
      XY\big(F_0(S)+e F_1(S)-A(S)X+H(S)Z\big)=1
\end{equation}
over \(\mathcal R_D(\Gamma,s,M)\) has a solution if and only
if \(e\in K_0\). Every solution has all three coordinates
in \(\mathbb Z[S,1/(1-S^M)]\).
The hypersurface is smooth over this smallest ring.
Its generic fibre is a split torus, with Zariski dense
solutions there at every affirmative input.
\end{theorem}

In particular, for every \(k\ge1\), taking
\(\Gamma=\mathbb Z\), \(s=k\) gives the same cubic with
\(S=T^k\) over \(D[T,1/(1-T^{Mk})]\).
The coefficients on each cover are obtained solely by
substitution. For \(\Gamma=\mathbb Q\) or \(\mathbb R\)
and \(s=1\), the coefficients themselves stay fixed.
If \(D\) is integrally closed these rings are normal.
Indeed a finite list of exponents in the positive cone
lies in a finitely generated free subgroup \(G\) containing
\(s\). The ring \(D[G_{\ge0}]\) is the intersection of
the Laurent polynomial ring \(D[G]\) and the valuation
ring of the smallest exponent on its fraction field.
Both are integrally closed. Localise and take the
directed union, noting that any integral equation and
the numerator and denominator of its proposed root
occur at a finite stage.

\subsection{Choice of the prime positions}

Use the circuit and positions \(P,B,I,q_v,c_v(e)\) of
Lemmas~\ref{lem:circuit40} and~\ref{lem:primepos40}
with \(n_0=3\). In this section write \(\kappa\) for
the shift called \(k\) in those lemmas and \(v\) for a
pair sum. Write \(b:=|B|\) and fix \(a:=10\).
We make all primes in \(B\) congruent to one modulo nine
and require \(\kappa\) to be at least a fixed positive
multiple of \(r\), keeping \(\kappa<r/50\).
Take two more disjoint sets of primes congruent to one
modulo nine,
\[
 \begin{aligned}
 \mathcal E&\subset(\kappa/5,\kappa/4),&
             |\mathcal E|&=a-1,\\
 \mathcal L&\subset(2r,5r/2),&
             |\mathcal L|&=a+b .
 \end{aligned}
\]
We can and do require that any product of two primes
in the three sets exceed \(2r\).

Here is a justification of these choices. In the proof
of Lemma~\ref{lem:primepos40}, take the integral positions
in \([0,L_*]\) before the final affine map and denote
the corresponding positive shift by \(k_*\).
Use the affine map \(j\mapsto 1+9(x+jy)\).
Choose \(9x/r\) in \((0.82,0.83)\) and \(9y/r\)
in \((\delta,2\delta)\), where the fixed rational
\(\delta>0\) is sufficiently small that
\(2\delta(L_*+k_*)<1/100\).
Then \(\kappa=9yk_*\).
The finite-complexity prime patterns theorem
\cite[Theorem~1.6]{TT36} applies to these forms.
Their linear parts are pairwise independent, and setting
\(x=y=0\) avoids zero modulo every prime. The local factors
are \(1+O(p^{-2})\) for large primes by pairwise independence,
so the main term is positive. The contribution of proper
prime powers is \(O(r^{3/2}(\log r)^{O(1)})\), by fixing
one such value and one other coordinate. The two extra
lists exist by the prime number theorem in the progression
\(1\bmod9\). All choices can be made by search.

Put
\[
 \begin{gathered}
 N:=\prod_{p\in B\cup\mathcal E\cup\mathcal L}p,\quad
 M:=2N,\qquad H_*:=2^{\omega(N)},\\
 L_0:=H_*-a+2,\qquad L_1:=H_*-2a-2b+4,\qquad L:=L_0+L_1 .
 \end{gathered}
\]
Here \(\omega(N)\) counts distinct prime factors.
Of the \(2H_*\) divisors of \(M\), the small ones, those
below \(2r\), are precisely \(1,2\) and \(p,2p\) for
\(p\in\mathcal E\cup B\).
The \(2a\) divisors \(1,2,p,2p\) with \(p\in\mathcal E\)
are all strictly below \(\kappa\).

Keep \(\Psi(S):=1+S+S^2\) and
\(Q(S):=(S+1+S^{-1})^{L_0}\).
Lemmas~\ref{lem:adjust41} and~\ref{lem:interpolate41}
apply to these new small divisors and lengths. For the
first, use any three primes of \(\mathcal L\).
For the second, the number of remaining indices exceeds
the number of rows by
\[
       2H_*-2a-2b-(L+2)=a-8>0 .
\]
Both signs occur on at least two remaining nodes, and
\(2L_0\ge L\), as required in that proof.
Take \(G\) from this interpolation, \(C:=2G\) and
\(H:=S^{2r}\Psi(S)^L\). Choose \(A,F_e:=F_0+eF_1\)
by~\eqref{eq:crt41}, with \(T,k\) replaced by
\(S,\kappa\). Thus for the units
\(U:=F_e-A X+H Z,\ V:=X\) the condition is
\begin{equation}\label{eq:portjets42}
\begin{aligned}
 U+C S^\kappa V&\equiv
  1+C S^\kappa+C\sum_{v\in I}c_v(e)S^{v+\kappa}
                                  &&\pmod{S^{2r}},\\
 U&\equiv1+GQ(S)(1-V)             &&\pmod{\Psi(S)^L}.
\end{aligned}
\end{equation}
The integral construction in Theorem~\ref{th:open41}
still works. Give zero exponents to \(p,2p\) for
\(p\in\mathcal E\), and otherwise use the same prescribed
small exponents and the two completions. In particular
this proves the forward implication and density.
The issue is descent on the covers.

\paragraph{A nonvanishing calculation.}

For a Dirichlet character \(\theta\), with its given
modulus, let \(c_j(\theta)\) be the constant term at
\(z=0\) of the Laurent expansion of
\[
           \sum_{n\ge1}\theta(n)n^{j-1}\exp(nz).
\]
The expression is rational in \(\exp z\) by periodicity
and differentiation. The series initially has
\(\operatorname{Re}z<0\).

\begin{lemma}\label{lem:constant42}
For \(j\ge2\) and \(\theta(-1)=(-1)^j\) one has
\(c_j(\theta)\ne0\).
\end{lemma}
\begin{proof}
First take \(\theta\) primitive of conductor \(f\).
The finite Fourier formula
\[
       \sum_{x\bmod f}\overline{\theta}(x)\exp(2\pi i nx/f)
            =\theta(n)\tau(\overline{\theta})
\]
has a nonzero Gauss sum. For units \(n\) this follows by
substitution. If \(n\) is a nonunit, multiplication by a
unit congruent to one modulo \(f/\gcd(n,f)\) on which
the character is nontrivial forces the sum to vanish.
Such a unit exists by primitivity. Fourier inversion
then gives nonvanishing of the Gauss sum.
The formula includes the trivial character of modulus one.

Use the logarithmic derivative partial fractions of
Lemma~\ref{lem:characters41} on each additive frequency.
More explicitly,
\[
 \sum_{n\ge1} n^{j-1}\exp(nw)
    =(-1)^j(j-1)!\sum_{\ell\in\mathbb Z}
                              (w-2\pi i\ell)^{-j}
 \qquad(\operatorname{Re}w<0).
\]
At \(w=z+2\pi i x/f\) take the constant term, omitting
the pure pole if it occurs. Summing over \(x\) gives
a nonzero scalar times
\(\sum_{n\in\mathbb Z\setminus\{0\}}\overline{\theta}(n)n^{-j}\).
The two signs agree, and the term at one dominates the
sum over \(n\ge2\) in absolute value. For an imprimitive
character remove the extra primes from the primitive
series by inclusion and exclusion. Each such prime \(p\)
multiplies the constant term by
\(1-\theta_{\rm prim}(p)p^{j-1}\), which is nonzero.
\end{proof}

\subsection{Descent on a finite cover}

Write \(S=T^k\) with \(k\ge1\), and work in
\(D[T,1/(1-T^{Mk})]\). We give a criterion on a unit
\(W\) with \(W(0)=1\). In it, rationality at a point
means that the indicated Taylor data come from the same
rational function of \(S\), with rational coefficients.

\begin{lemma}\label{lem:cover42}
Either of the following pairs of conditions forces \(W\)
to belong to \(\mathbb Z[S,1/(1-S^M)]^\times\).
\begin{enumerate}
\item \(W\equiv1\bmod T^{k\kappa}\) and
\(W\equiv1\bmod\Psi(T^k)^{L_0}\).
\item At zero \(W\) agrees with a rational function of
\(S\) modulo \(T^{k(2r-\kappa)}\), and at the zeros of
\(\Psi(T^k)\) it agrees with a rational function of \(S\)
modulo \(\Psi(T^k)^{L_1}\).
\end{enumerate}
The rational functions in (ii) may differ at the two
moduli. They are regular at the indicated points.
\end{lemma}

\begin{proof}
Set \(R=\kappa,\ J=L_0\) in (i) and
\(R=2r-\kappa,\ J=L_1\) in (ii). Factor \(W\) over the
roots of unity of order dividing \(Mk\), with signed
integer exponents. As in Lemma~\ref{lem:characters41}
use the basis
\[
  E_{\chi,d}=\sum_{x\bmod f}\chi(x)[1-\zeta_f^x T^d],
  \qquad f\mid Mk,\quad \chi\text{ primitive of conductor } f,
  \qquad d\mid Mk/f .
\]
The same proof works for arbitrary \(Mk\). The first
coefficient is a nonzero Gauss sum by the proof of
Lemma~\ref{lem:constant42}, and the number of vectors is
\[
 \sum_{v\mid Mk}\sum_{f\mid v}
 \#\{\chi\text{ primitive of conductor }f\}
                  =\sum_{v\mid Mk}\varphi(v)=Mk .
\]
Here a character modulo \(v\) is counted by its unique
primitive inducing character, obtained by taking the least
modulus on each prime-power factor.

Project the exponent vector to one character at a time.
The group acts by permuting the roots of unity and fixes
the scalars of the vector space. Before projection our
integer exponent vector and each of its translates have
the same prescribed data, since these data are rational
functions of \(T^k\). This follows by conjugating the
coefficients in the two Taylor congruences, including
all the roots of \(\Psi(T^k)\) together.
For every nontrivial component the logarithmic coefficients
of degrees \(d<kR\) vanish. In the trivial component
they vanish in that range whenever \(k\nmid d\).
The first nonzero term of \(E_{\chi,d}\) has degree \(d\)
and its other terms have degrees divisible by \(d\).
Consequently all these indices can be removed in increasing
order. For the trivial component this works because no
divisor of an index not divisible by \(k\) is divisible
by \(k\).

For the rest of the proof fix \(\chi\) and group its
remaining indices by
\[
 h:=k/\gcd(k,d),\qquad g:=k/h,\qquad
                 d=g u,\quad u\mid M,\quad
                 (u,h)=1,\quad fu\mid hM.
\]
We shall annihilate the groups in decreasing order of \(h\),
retaining only \(h=1\) for the trivial character.
In every group to be removed, \(u\ge hR\) by the preceding
paragraph.

\emph{Projection to the frequencies of order \(h\).}
For \(2\le j<J\), take the \(j\)-th logarithmic derivative
with respect to \(T\,d/dT\). On the \(k\) points above
each primitive cube root project the values onto the
frequencies of exact order \(h\) for multiplication by
\(k\)-th roots of unity. This projection gives zero.
Indeed the derivatives through these orders agree on
each orbit, since \(T\,d/dT\) on functions of \(S\)
equals \(kS\,d/dS\). For \(h=1\) we are treating only
a nontrivial character, whose data vanish after projection
to that character.

A term with index \(d\) has frequencies of order dividing
\(k/\gcd(k,d)\), so groups with smaller index \(h\)
do not contribute. In the current group put \(Z=T^g\).
The logarithmic derivative of \(E_{\chi,d}\) has series
\[
 -\tau(\chi)(gu)^j
       \sum_{n\ge1}\overline\chi(n)n^{j-1}Z^{un}.
\]
The frequency projection keeps precisely \((n,h)=1\)
because \((u,h)=1\). Here \(\lambda\) in the next display is a primitive cube
root of unity. These identities hold first inside
the unit disk and then as rational functions.
Writing \(c_u\) for the coefficient of the basis element
in this group, we obtain
\begin{equation}\label{eq:orbit42}
 \sum_u c_u u^j
       \sum_{\substack{n\ge1\\(n,h)=1}}
                  \overline\chi(n)n^{j-1}Z^{un}=0
                     \qquad(Z^h=\lambda\ \text{or}\ \lambda^{-1}).
\end{equation}
The inner expressions are regular at those points,
since the projection averages rotations of functions
whose poles satisfy \(T^{Mk}=1\), and \(3\nmid M\).
Below, evaluation of a series at a root of unity always
means evaluation of its rational continuation.

\emph{Obtaining separate power sums.}
For each \(u\) put
\[
 \epsilon_u:=
       \begin{cases}1&u\equiv1\pmod3,\\ -1&u\equiv-1\pmod3,\end{cases}
 \qquad x_u:=\epsilon_u u,\qquad b_u:=\chi(\epsilon_u)c_u .
\]
Thus \(x_u\equiv1\bmod3\). We derive equations
\begin{equation}\label{eq:moment42}
                  \sum_{u\in I} b_u x_u^j=0\qquad(2\le j<J)
\end{equation}
for groups \(I\) of controlled size, or differences
of two such sums. The groups will be independent of \(j\).

First let \(3\nmid h\). Taking \(Z\) of order three
in~\eqref{eq:orbit42} gives~\eqref{eq:moment42} on
the whole group of indices. If \(p\ge5\) divides \(h\),
we can also take \(Z\) of order \(3p\).
We then get~\eqref{eq:moment42} separately on each
residue class of \(x_u\bmod p\).
Here are the details. Use \(Z=\lambda^v\zeta_p^w\)
with \(v,w\) ranging over the invertible residues,
and omit the \(p\)-factor for the first assertion.
Choose any character \(\eta\) modulo \(p\), with
\(\eta=1\) when the factor is absent. Choose the
character \(\rho\) modulo three such that
\[
                 \rho(-1)\eta(-1)=(-1)^j\chi(-1).
\]
Weight the equations by \(\overline\rho(v)\overline\eta(w)\)
and sum. The \(p\)-sum gives a nonzero constant times
\(\eta(u)\eta(n)\) since \(p\nmid un\). For the principal
character the constant is \(-1\). For nonprincipal
\(\rho\) the three-sum gives a nonzero constant times
\(\rho(u)\rho(n)\). The remaining scalar is nonzero
by Lemma~\ref{lem:constant42} for the character
\(\overline\chi\,\eta\,\rho\) with primes of \(h\)
excluded. To see this directly, replace \(Z\) by
\(Z\exp(z)\) and take the constant term at zero.
Replacing \(z\) by \(uz\) does not affect that term,
even for a Laurent expansion. If \(\rho\) is principal,
the three-sum is \(-1+3\,1_{3\mid n}\).
Use instead \(\theta:=\overline\chi\,\eta\) with primes
of \(h\) excluded and no factor at three.
This gives the nonzero multiplier
\(-1+3^j\theta(3)\) on \(c_j(\theta)\), since
\(3\nmid f\). In both cases the equation becomes
\[
        \sum_u c_u u^j\rho(u)\eta(u)
           =\sum_u b_u x_u^j\eta(x_u)=0 .
\]
Orthogonality gives the two assertions.

Now let \(3^v\Vert h\), \(v\ge1\). Take \(Z\) of order
\(3^{v+1}\), and sum over the primitive roots of that order
with weights \(\overline\eta\), for every primitive
character \(\eta\) modulo \(3^{v+1}\) satisfying
\(\eta(-1)=(-1)^j\chi(-1)\). All \(n\) in the sum are
prime to three. The Gauss formula and
Lemma~\ref{lem:constant42} give
\[
                       \sum_u b_u x_u^j\eta(x_u)=0 .
\]
The invertible residue group is the product of
\(\{1,-1\}\) and the subgroup of residues one modulo
three. On the second factor the characters just used
are exactly those nontrivial on the kernel of reduction
modulo \(3^v\), regardless of the prescribed parity.
Thus by finite Fourier inversion, in each class modulo
\(3^v\) the three sums of \(b_u x_u^j\) over its lifts
modulo \(3^{v+1}\) are equal. For \(v=1\) only two
lifts can occur. Indeed \(x_u\equiv1\bmod9\) for odd
\(u\) and \(x_u\equiv-2\bmod9\) for even \(u\).
Hence the sums vanish separately in that case. For
\(v>1\) each triple involves only one parity of \(u\).

\emph{Counting the columns.}
The equations just obtained force zero coefficients
on any group in~\eqref{eq:moment42} of size at most
\(J-2\), since the \(x_u\) are distinct and nonzero.
For two equal sums apply the same argument to their
difference if their combined size is at most \(J-2\).

Suppose first that a prime of \(M\) is excluded from
\(u\) by \((u,h)=1\) or \(fu\mid hM\).
Before the cutoff \(u\ge hR\), the possible \(u\)'s
are all divisors of \(M\) omitting the excluded primes,
or none. Two exclusions give at most \(H_*/2\) choices,
below both bounds. With one odd prime excluded there
are \(H_*\) choices. In (i) at least \(2a-2\) are
below \(h\kappa\), and in (ii) at least \(2a+2b-2\)
are below \(h(2r-\kappa)\). These leave at most
\(L_0-2\) and \(L_1-2\), respectively. If only two
is excluded, \(h\) is even. Otherwise \(f\mid hM\)
would have two-part at most two, and a primitive
conductor cannot have two-part exactly two.
Of the \(H_*\) odd divisors at least \(a\) disappear
in (i), and in (ii) all \(a+b\) small odd divisors
and the \(a+b\) primes of \(\mathcal L\) disappear,
since \(h(2r-\kappa)>5r/2\).

Finally suppose no prime is excluded. Then \(h\) is
odd and \(f\mid h\). The case \(h=1\) would be the
trivial character we are retaining. Pair every odd
divisor \(u\mid N\) with \(2u\). For \(3\nmid h\),
choose \(p\ge5\) dividing \(h\). No class of
\(x_u\bmod p\) contains both members of a pair,
since \(x_{2u}=-2x_u\). For \(3\mid h\) the same bound
holds by the separation modulo nine, for each single
class when \(v=1\) and for each entire triple when
\(v>1\). There are \(H_*\) pairs. In (i) both members
of at least \(a\) pairs disappear, and in (ii) both
members of at least \(2(a+b)\) pairs disappear since
\(h\ge3\) and \(h(2r-\kappa)>5r\). This verifies all
column bounds, including those for differences.

The descending induction leaves only the trivial
character at \(h=1\), whose indices are multiples of
\(k\). Its formal factors are \([1-T^{ku}]\).
Thus the original multiplicities are constant on
each fibre of \(\xi\mapsto\xi^k\) and on each Galois
orbit. Grouping the integer multiplicities first into
factors \(1-\xi^k S\) and then into normalised cyclotomic
polynomials gives the claimed integral unit.
\end{proof}

\paragraph{Recovering all three coordinates.}

\begin{proof}[Proof of Theorem~\ref{th:port42}]
First take the cover \(S=T^k\). The unit \(U\) of
\eqref{eq:portjets42} satisfies Lemma~\ref{lem:cover42}(i).
Its normalised factorisation over the integers is a
product of integral powers of \(1-S^d\), \(d\mid M\),
by induction on cyclotomic factors. Since it agrees
with one through degrees below \(\kappa\), the exponents
at all \(2a\) initial divisors vanish in increasing
order. In particular \(U\equiv1\bmod S^{\min B}\).
The first congruence determines \(V\) modulo
\(T^{k(2r-\kappa)}\) as a rational polynomial in \(S\)
with constant term one, by division by \(C S^\kappa\)
over the fraction field. At the roots of \(\Psi(T^k)\)
we have
\[
                  V\equiv1-\frac{U-1}{GQ(S)}
                                    \pmod{\Psi(T^k)^{L_1}} .
\]
The right hand side is a rational function of \(S\)
regular there, since \(U-1\) vanishes to order at least
\(L_0\) at both primitive cube roots. Thus
Lemma~\ref{lem:cover42}(ii) applies to \(V\).

Now \(V\equiv1\bmod S^{\min B-\kappa}\), so the
initial \(2a\) factors of \(V\) are absent as well.
The two units have exactly the expansions
\eqref{eq:short41} through degrees below \(2r\).
The linear terms satisfy~\eqref{eq:copy41} and the
coefficients at the specified degrees \(v+\kappa\)
are \(C\) times the required sums of products.
This recovers~\eqref{eq:wire40} over \(\mathbb Z\).
The inverse product gives \(Y\) over the smallest ring.
For \(Z=(U+A V-F_e)/H\), clear the powers of \(1-S^M\)
in the numerator. Divisibility of the resulting polynomial
by \(H(T^k)\) after substitution holds over the fraction
field because the inverted binomial is coprime to
\(H(T^k)\). Monic division by \(H(S)\) over \(\mathbb Z\)
has zero remainder, since a nonzero remainder would
remain nonzero and of smaller degree after substitution.

For an arbitrary \(\Gamma\), choose the finitely generated
subgroup containing \(s\) and all exponents used by the
solution, the two units and their inverses. Choose a basis
of it in which \(s=k s_0\), \(k\ge1\), with \(s_0\)
the first basis vector. In particular \(s_0>0\).
Write \(T=[s_0]\). In the full group ring after
localisation, all the other basis variables are Laurent
indeterminates over \(D[T,T^{-1},1/(1-T^{Mk})]\).
A unit in these variables is one monomial times a unit
of the coefficient ring, by comparison of extreme
exponents. Its coefficient in turn is a power of \(T\)
times a unit of \(D[T,1/(1-T^{Mk})]\) of order zero
at \(T=0\). Both original units have smallest exponent
zero in \(\Gamma\), since they and their inverses lie
in the positive cone localisation. Independence of the
basis therefore removes all the other variables and the
extra power of \(T\). This places \(U,V\) on the finite
cover. The formula for \(Z\) places it in the same
Laurent coefficient ring and its nonnegative order
removes any pole at zero. The result on the cover now
applies. Finally the partial derivative in \(Y\) equals
\(Y^{-1}\), and the generic change to \(U,V\) identifies
the surface with a split torus, as claimed.
\end{proof}

\begin{example}
Consider \(M=38,\ k=9\) only as a model for the frequency
calculation. The divisor \(d=19\) gives \(g=1,\ h=9,\ u=19\)
and \(d=38\) gives \(u=38\). Their signed nodes are
\(19,-38\). Modulo nine they are \(1,7\), so they already
belong to different classes before lifting to modulus
\(27\). By contrast \(d=57\) gives \(g=3,\ h=3,\ u=19\)
and is treated at the next stage. These numbers illustrate
the projection and do not specify the prime list for a
universal equation.
\end{example}

\subsection{The effect of inverting the chosen monomial}

The choice of an order can be eliminated. Let \(C\) be any
additive submonoid of a torsion-free abelian group, containing
zero. Thus it may contain nonzero elements together with their
negatives. For \(0\ne s\in C\) put \(S=[s]\) and
\[
            R=D[C][1/(1-S^M)] .
\]
All elements of the monoid algebra have finite support.
This is a domain since any finite calculation before localisation
takes place in the group algebra of a finitely generated
torsion-free abelian group.

\begin{theorem}\label{th:monoid42}
Use the same \(M,A,H,F_0,F_1\) as in
Theorem~\ref{th:port42}, for every characteristic-zero
domain \(D\) and every \(C,s\) as above.
If \(-s\notin C\), then for each \(e\) the solutions of
\eqref{eq:port42} in \(R\) are exactly those in
\(\Z[S,1/(1-S^M)]\). In particular the set of soluble inputs
is \(K_0\). If \(-s\in C\), every input is soluble, with
\(X=Y=1\). These alternatives are equivalent to \(S\)
being a nonunit or a unit of \(R\), respectively.
\end{theorem}
\begin{proof}
If \(S\) has an inverse in \(R\), then \(S f=(1-S^M)^j\)
for some \(f\in D[C]\) and \(j\ge0\). Comparison at exponent
zero gives \(-s\in C\). The converse is immediate. In this
case \eqref{eq:crt41} gives
\[
  1+A-F_e=\Psi^L B_e,\qquad B_e\in\Z[S].
\]
With \(Z=S^{-2r}B_e\) one has \(F_e-A+HZ=1\).

Now suppose \(-s\notin C\) and fix a solution. Choose
\(a_1,\ldots,a_m\in C\) to include all exponents of its
three numerators after clearing the inverted binomial.
Let \(G\) be the subgroup generated inside the
ambient group by these elements and \(s\). It is finitely
generated and torsion-free, hence free abelian. In
\(G\otimes_{\Z}\mathbb R\) the cone spanned by \(s,a_1,\ldots,a_m\)
does not contain \(-s\). Otherwise a nonnegative rational
representation exists by rational linear elimination.
Clearing denominators gives \(-ns\in C\) for some positive
integer \(n\), whence \(-s=-ns+(n-1)s\in C\).
Separation of a point from a closed polyhedral cone therefore
gives an integral linear form \(\phi:G\to\Z\) with
\[
                  k=\phi(s)>0,\qquad \phi(a_i)\ge0 .
\]
Indeed the separating inequalities have rational data, and
we can scale the strict inequality to \(\phi(s)\ge1\)
before rational elimination and clearing.

Let \(C_0\) be the monoid generated by this finite list
and \(s\). Use coefficients in the domain \(D'=D[\ker\phi]\)
and write \(U^b\) for its basis monomials. There is an injection
\[
 D[C_0]\longrightarrow D'[T],\qquad
         [a]\longmapsto U^{ka-\phi(a)s}\,T^{\phi(a)} .
\]
Indeed \(ka-\phi(a)s\in\ker\phi\), and equality of both
exponents for \(a,a'\) gives \(ka=ka'\), hence \(a=a'\).
The correction in the first exponent sends \(S\) to \(T^k\)
with coefficient one. Localising gives an injection into
\(D'[T,1/(1-T^{Mk})]\). The image solution belongs to
\(\Z[T^k,1/(1-T^{Mk})]^3\) by Theorem~\ref{th:port42}.
This entire smaller ring is the image of the prescribed
integral ring. Injectivity proves descent of the original
coordinates. Extension supplies the reverse inclusion.
\end{proof}

\begin{example}
Take \(C=\Z\times\{0,2,3,4,\ldots\}\), \(s=(1,2)\).
The monoid algebra is \(D[u,u^{-1},v^2,v^3]\).
It contains a Laurent variable and lacks \(v\).
The choice \(\phi(i,j)=j\) sends \(u^iv^j\) to
\(U^{2i-j}T^j\), in particular \(uv^2\) to \(T^2\).
Thus even on this nonnormal ring with \(1-(uv^2)^M\)
inverted, every solution descends to the integral ring in
\(uv^2\). Adjoining \(v^{-1}\) makes \(uv^2\) a unit
and supplies the displayed solution at every input.
\end{example}

The classification concerns this one indexed family.
In the unit case it gives no algorithm for deciding
arbitrary equations over \(R\).

\section{Finite examples}

The script \texttt{checks/check\_open41.py} tests two
parts of the proof separately. For \(N=35\) it checks
\eqref{eq:node41} in the field of \(421\) elements.
This field contains the required roots of unity,
including the values of all \(24\) characters.
The script computes logarithmic derivatives of orders
two through ten directly from the factors. It verifies
the signed power formula and nonvanishing in all
\(630\) cases.

For an example of interpolation take \(N=5\cdot7\cdot13\cdot19\),
with the four indices \(1,2,5,10\) reserved, and take
\(L_0=6,L_1=4\). The product
\[
                V=\frac{(1-T^{65})^3}
                          {(1-T^5)(1-T^{95})^2}
\]
has value one at \(\lambda\) and is unchanged by
inverting \(T\). The matrix of the four initial conditions
and the eight higher derivatives has rank \(12\) on the
\(28\) available columns. Prescribing \(2G\) at index
five and zero at the other three reserved indices,
the script computes a multiplier \(G\) for this example
and checks~\eqref{eq:lift41} by direct expansion through
degree nine in \(t\) at \(T=\lambda\exp(t)\), over
\(\mathbb Q(\lambda)\). The nonconstant part of the target
has nonzero coefficients at degrees eight and nine.

The file \texttt{checks/open41.json} records both tests.
The two examples concern individual identities with
small indices. Neither example encodes the full circuit.

For the cover argument \texttt{checks/check\_port42.py}
uses \(M=38\) and thirteen orders including \(9,25,27,38\).
It compares the projection of the derivative on a rotation
orbit with differentiation of a periodic rational function.
The output contains 4072 comparisons and 72 tests of column
rank in finite fields. These are independent checks on
small matrices.
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}